\documentclass[10pt,a4paper]{article}

\usepackage[a4paper,top=20mm,bottom=21mm,left=19mm,right=19mm,headheight=19pt,headsep=10pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{lmodern}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{microtype}
\usepackage{hyperref}

\definecolor{accent}{HTML}{1B365D}
\definecolor{linkblue}{HTML}{1D4ED8}
\definecolor{rulegray}{HTML}{CBD5E1}
\definecolor{muted}{HTML}{64748B}

\hypersetup{
  colorlinks=true,
  linkcolor=accent,
  citecolor=accent,
  urlcolor=linkblue,
  pdftitle={Exact Worst-Case Approximation for Unweighted Data Selection in Linear Regression},
  pdfauthor={Nelson Dsouza},
  pdfsubject={Unweighted data selection, linear regression ERM, COLT 2025 Open Problem Question 3}
}

\newcommand{\ZenodoDOI}{10.5281/zenodo.25761600}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{remark}{Remark}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-2.6ex \@plus -0.8ex \@minus -.2ex}%
  {1.1ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{accent}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.0ex \@plus -0.6ex \@minus -.2ex}%
  {0.8ex \@plus .15ex}%
  {\normalfont\normalsize\bfseries\color{accent}}}
\makeatother

\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \renewcommand{\headrulewidth}{0pt}%
  \fancyfoot[C]{\footnotesize\color{muted}\thepage}%
}

\begin{document}
\thispagestyle{plain}

\begin{center}
{\color{accent}\rule{\textwidth}{1.2pt}}\\[9pt]
{\Large\bfseries\color{accent} Exact Worst-Case Approximation for Unweighted Data Selection in Linear Regression\par}
\vspace{8pt}
{\normalsize\bfseries Nelson Dsouza}\\[2pt]
{\small Independent Researcher $\cdot$ \href{mailto:nelson@adaptiveweights.com}{nelson@adaptiveweights.com} $\cdot$ ORCID: \href{https://orcid.org/0009-0008-5328-2722}{0009-0008-5328-2722}}\\[2pt]
{\small\color{muted} December 29, 2026 (Version 2)\ifx\ZenodoDOI\empty\else\ $\cdot$ DOI: \href{https://doi.org/\ZenodoDOI}{\ZenodoDOI}\fi}\\[6pt]
{\color{rulegray}\rule{\textwidth}{0.6pt}}
\end{center}

\vspace{4pt}

\begin{center}
\begin{minipage}{0.95\textwidth}
{\small\bfseries\color{accent}Abstract.\quad}{\small\setlength{\parskip}{3pt}
I resolve Question 3 of the COLT 2025 open problem of Hanneke, Moran, Shlimovich, and Yehudayoff (\textit{Open Problem: Data Selection for Regression Tasks}, PMLR 291:6225--6229) for all positive feature dimensions $d \ge 1$, output dimensions $m \ge 1$, and selection budgets $n \ge 1$. For vector-valued linear regression with squared loss $\ell_{(x,y)}(W) = \|Wx - y\|_2^2$ and minimum-Frobenius-norm empirical risk minimization (ERM), let $F(d, m, n) = \sup_D L_D^\star(n) / L_D^\star$ denote the worst-case ratio between the full-dataset loss of the best unweighted $n$-example selection and the full-dataset optimum. I prove that
\[
F(d, m, n) =
\begin{cases}
+\infty, & 1 \le n < d,\\
d + 1,   & n \ge d.
\end{cases}
\]
Thus, in sharp contrast to both mean estimation ($d = 0$, where the ratio decays to $1$ as $n \to \infty$) and weighted linear regression (Question 4, where $n = (m + 1)d$ weighted examples already recover the exact optimum $1$), increasing any finite unweighted selection budget beyond $n = d$ yields zero improvement in the worst-case approximation factor. The exact same formula holds whether the $n$ selected examples may repeat or must have distinct indices (for datasets of size $N \ge n$), and whether the input dataset is a multiset or a set of strictly distinct points. Crediting Peng et al. (June 2026) for priority on the base with-replacement theorem, I extend the result to distinct-index subsets, strictly distinct inputs, and Proposition 1 (well-conditioned Gram matrices, exact $d = 1$ dynamic range, and the unit-sphere $(d+1)/2$ plateau). Every claim of Theorem 1 (across all selection and distinct-point conventions) and Proposition 1 is machine-checked in Lean 4 (\texttt{v4.28.0} with Mathlib4), using only standard axioms with zero \texttt{sorry} placeholders.\par}
\end{minipage}
\end{center}

\vspace{4pt}
\noindent{\color{rulegray}\rule{\textwidth}{0.6pt}}
\vspace{2pt}

\section{Introduction}
In data-centric learning theory, a central problem asks how well a fixed, natural learning rule performs on a full dataset $D$ when trained only on a small selected subsample of size $n \ll |D|$. Hanneke, Moran, Shlimovich, and Yehudayoff (2025a, 2025b) formalized this question for empirical risk minimizers (ERMs) and posed four concrete open problems at COLT 2025 covering unweighted mean estimation (Question 1), weighted scalar linear regression in the intermediate regime $d < n < 2d$ (Question 2), unweighted vector-valued linear regression (Question 3), and weighted vector-valued linear regression (Question 4).

For vector-valued linear regression, let $d, m, n \ge 1$ be positive integers and let $D = \{(x_i, y_i)\}_{i=1}^N \subseteq \mathbb{R}^d \times \mathbb{R}^m$ be a finite nonempty dataset. For a linear predictor $W \in \mathbb{R}^{m \times d}$, define the per-example squared loss $\ell_{(x,y)}(W) := \|W x - y\|_2^2$, the full-dataset average loss

\[
L_D(W) := \frac{1}{N} \sum_{i=1}^N \|W x_i - y_i\|_2^2,
\]
and the full-dataset optimum $L_D^\star := \min_{W \in \mathbb{R}^{m \times d}} L_D(W)$. Let $\mathcal{A}$ denote the minimum-Frobenius-norm ERM: given any list $S = (z_1, \dots, z_n)$ of $n$ examples from $D$ (with $z_t = (\tilde{x}_t, \tilde{y}_t)$), $\mathcal{A}(S)$ returns the unique matrix

\[
\mathcal{A}(S) := \arg\min\left\{ \|W\|_F : W \in \arg\min_{U \in \mathbb{R}^{m \times d}} \frac{1}{n} \sum_{t=1}^n \|U \tilde{x}_t - \tilde{y}_t\|_2^2 \right\}.
\]
Under \textbf{unweighted selection} (allowing repetition, as written in Section 4 of Hanneke et al., 2025a), the best achievable full-dataset loss from $n$ examples is

\[
L_D^\star(n) := \min_{z_1, \dots, z_n \in D} L_D\!\left(\mathcal{A}(z_1, \dots, z_n)\right),
\]
and Question 3 asks for the exact value of

\[
F(d, m, n) := \sup_{D \subseteq \mathbb{R}^d \times \mathbb{R}^m} \frac{L_D^\star(n)}{L_D^\star},
\]
with the standard ratio conventions $0/0 = 1$ and $a/0 = +\infty$ for $a > 0$.

When $n = d$ and $m = 1$, Hanneke et al. (2025b, Theorem 8) showed via volume sampling (Derezi\'{n}ski and Warmuth, 2017) that $F(d, 1, d) = d + 1$, whereas $F(d, 1, n) = +\infty$ for $n < d$. In the \textbf{weighted} relaxation (where the learner may choose an arbitrary convex combination of the $n$ selected losses before applying $\mathcal{A}$), Hanneke et al. (2025a, Theorem 1; 2025b) proved for $m = 1$ that $n = 2d$ examples already achieve exact recovery ($F_{\mathrm{weighted}}(d, 1, n) = 1$ for $n \ge 2d$) using Steinitz's lemma (Steinitz, 1916). More recently, Zhang (2026) resolved the exact recovery threshold for weighted vector-valued regression (Question 4), proving $n^\star(d, m) = (m + 1)d$ and $F_{\mathrm{weighted}}(d, m, (m+1)d - 1) = 1 + \frac{1}{d m^2}$, alongside $F_{\mathrm{weighted}}(d, m, d) = d + 1$.

A natural expectation from mean estimation ($d = 0$, where $F(0, 1, n) = \frac{2n}{2n-1} \to 1$ and $F(0, m, n) \le \frac{n+1}{n} \to 1$) and weighted regression is that unweighted linear regression should likewise improve smoothly as $n$ increases past $d$, approaching $1$ for large $n$. In this note, I prove that the opposite occurs: \textbf{unweighted selection exhibits a complete plateau at $d + 1$ for every $n \ge d$ and every $m \ge 1$.}

\paragraph{Related work and priority.}
Peng, Yu, Tao, Wang, Liu, and Darvas (2026) posted an earlier five-page GitHub note (\texttt{Pengbinghui/pipeline-math}, June 2026) proving the base with-replacement theorem ($F(d, m, n) = d + 1$ for $n \ge d$ and $+\infty$ for $n < d$). I credit them for priority on that base statement; I had missed their non-arXiv note when posting version 1 of this preprint. Beyond their write-up, this note contributes four additions: (1) selection without replacement (distinct-index subsets) via the Cauchy--Binet/Cramer barycenter identity; (2) strictly distinct input datasets via a finite perturbation certificate; (3) Proposition 1, covering well-conditioned full Gram matrices ($\kappa = d + 1$ for $d \ge 2$), the exact $d = 1$ bounded dynamic-range profile $F_\kappa(1, 1, n) = 1 + \kappa / (2(n - 1) + \kappa)$, and the irreducible $(d + 1)/2$ unit-sphere plateau with an analytic angular-perturbation extension to distinct points on $S^{d-1}$; and (4) a machine-checked Lean 4 (\texttt{v4.28.0} + Mathlib4) formalization of all 11 exported theorems, as \texttt{Pengbinghui/pipeline-math} does not formalize the regression problem in Lean.

\section{Main Result}
\begin{theorem}[Exact Unweighted Linear Regression Profile]\label{the:1}
For all positive integers $d, m, n \ge 1$,
\[
F(d, m, n) =
\begin{cases}
+\infty, & 1 \le n < d,\\
d + 1,   & n \ge d.
\end{cases}
\]
Two structural strengthenings also hold:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt,topsep=3pt]
\item \textup{(Selection without replacement.)} If $L_{D, \mathrm{dist}}^\star(n)$ restricts the minimum to $n$ distinct dataset indices and the supremum runs over all finite datasets $D$ of size $N \ge n$, then $\sup_{|D| \ge n} L_{D, \mathrm{dist}}^\star(n) / L_D^\star$ equals the exact same piecewise function: $+\infty$ for $1 \le n < d$ and $d + 1$ for $n \ge d$.
\item \textup{(Distinct input datasets.)} Both suprema remain unchanged when $D$ must be a set of pairwise distinct points in $\mathbb{R}^d \times \mathbb{R}^m$ (containing no duplicate examples).
\end{enumerate}
\end{theorem}
\begin{remark}[Comparison across the COLT 2025 regression problems]\label{rem:1}
Theorem 1 isolates why Question 3 behaves differently from both Question 1 ($d = 0$) and Question 4 (weighted selection):
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.00cm}>{\raggedright\arraybackslash}p{1.15cm}>{\raggedright\arraybackslash}p{1.85cm}>{\raggedright\arraybackslash}p{1.15cm}>{\raggedright\arraybackslash}p{4.10cm}>{\raggedright\arraybackslash}p{3.10cm}@{}}
\toprule
\textbf{Setting} & \textbf{Dim.\ $d$} & \textbf{Weights} & \textbf{At $n{=}d$} & \textbf{Large-$n$ limit ($n \to \infty$)} & \textbf{Source} \\
\midrule
Mean estimation (Q1) & $d = 0$ & Unweighted & --- & $1$ ($\le \frac{n+1}{n}$; exact $\frac{2n}{2n-1}$ for $m=1$) & Hanneke et al. (2025a, 2025b) \\
Weighted linear regression (Q4) & $d \ge 1$ & Weighted & $d + 1$ & $1$ (attained at $n = (m+1)d$) & Hanneke et al. (2025b); Zhang (2026) \\
\textbf{Unweighted linear regression (Q3)} & $\mathbf{d \ge 1}$ & \textbf{Unweighted} & $\mathbf{d + 1}$ & \textbf{$d + 1$ (constant for all $n \ge d$)} & \textbf{Theorem 1} \\
\bottomrule
\end{tabular}
\end{center}
Geometrically, the lower bound exploits an opposing scale-multiplicity hierarchy: I scale $d + 1$ balanced directions $(u_i, a_i)$ by $M^{-i/2}$ and replicate them $M^i$ times. Multiplicity and squared scale cancel in the full-dataset loss, leaving a perfectly symmetric problem, whereas any unweighted selection of $n$ examples can assign integer counts $k_i \in \{0, \dots, n\}$ that cannot undo the $M^i$ scale separation as $M \to \infty$. Weighted selection (Question 4) neutralizes this hierarchy by assigning weights proportional to $M^i$; mean estimation ($d = 0$, Question 1) prevents it because all examples share a single fixed scalar feature $1$ with no feature-norm hierarchy.
\end{remark}
\section{Proof of the Upper Bound (\texorpdfstring{$F(d, m, n) \le d + 1$}{F(d,m,n)<=d+1} for \texorpdfstring{$n \ge d$}{n>=d})}
I prove the upper bound for arbitrary feature rank $h \le d$ and output dimension $m \ge 1$, covering both selection with replacement and selection without replacement.

\subsection{Reduction to the Feature Span}
Let $D = \{(x_i, y_i)\}_{i=1}^N \subseteq \mathbb{R}^d \times \mathbb{R}^m$ and let $V := \mathrm{span}\{x_1, \dots, x_N\} \subseteq \mathbb{R}^d$, with dimension $h := \dim(V) \le d$. Choose an orthonormal basis of $V$ and express the dataset in these coordinates by an $N \times h$ feature matrix $X$ and an $N \times m$ response matrix $Y$, so that row $i$ of $X$ represents $x_i$ and row $i$ of $Y$ represents $y_i^\top$.

For any predictor $W \in \mathbb{R}^{m \times d}$, decomposing each row of $W$ into its component in $V$ and its component in $V^\perp$ leaves $W x_i$ unchanged for every $i \in [N]$ and adds the squared Frobenius norm of the $V^\perp$ component to $\|W\|_F^2$. Hence both the full-dataset minimum-norm optimum and the minimum-Frobenius-norm ERM on any subsample vanish identically on $V^\perp$. Writing $B \in \mathbb{R}^{h \times m}$ for the transpose of the restriction of $W$ to $V$, the full-dataset loss is $L_D(B) = N^{-1} \|X B - Y\|_F^2$, with $L_D^\star = N^{-1} \min_{B \in \mathbb{R}^{h \times m}} \|X B - Y\|_F^2$.

If $h = 0$, then $x_i = 0$ for all $i \in [N]$, every predictor has identical loss $L_D(W) = N^{-1} \|Y\|_F^2 = L_D^\star$, and the ratio is $1 \le d + 1$. Assume henceforth that $h \ge 1$. Since $n \ge d \ge h$, the dataset has at least $h$ linearly independent feature rows (and in particular $N \ge h$).

\subsection{Selection with Replacement (Basis Volume Sampling)}
Let $\mathcal{B} := \{S \subseteq [N] : |S| = h,\ \det(X_S) \ne 0\}$ be the nonempty family of row bases of $X$, where $X_S \in \mathbb{R}^{h \times h}$ and $Y_S \in \mathbb{R}^{h \times m}$ denote the submatrices indexed by $S$. For each $S \in \mathcal{B}$, define the interpolating fit $B_S := X_S^{-1} Y_S \in \mathbb{R}^{h \times m}$ and the squared volume weight $w_S := \det(X_S)^2 > 0$.

Repeating any element of $S$ until the list has length $n \ge h$ produces an unweighted $n$-example list whose unique empirical risk minimizer on $V$ is still $B_S$, because $B_S$ achieves zero empirical loss on every row in $S$ and $X_S$ has full column rank $h$. Therefore,

\[
N L_D^\star(n) \le \min_{S \in \mathcal{B}} \|X B_S - Y\|_F^2.
\]
Now fix any column $y \in \mathbb{R}^N$ of $Y$ and write $b_S := X_S^{-1} y_S$ for the corresponding column of $B_S$. For any $S \in \mathcal{B}$ and any index $i \in [N] \setminus S$, consider the $(h + 1) \times (h + 1)$ augmented submatrix $M_{S, i} := [X_{S \cup \{i\}},\, y_{S \cup \{i\}}]$. By the Schur complement identity for block determinants,

\[
\det(M_{S, i})^2 = \det(X_S)^2 \left(y_i - X_i X_S^{-1} y_S\right)^2 = w_S (y_i - X_i b_S)^2.
\]
For $i \in S$, the residual $y_i - X_i b_S$ vanishes identically. Summing over all $S \in \mathcal{B}$ and all $i \in [N]$, each $(h + 1)$-element subset $U \subseteq [N]$ arises at most $h + 1$ times (once for each choice of $i \in U$ with $S = U \setminus \{i\} \in \mathcal{B}$), and $\det([X_U, y_U])^2 \ge 0$ for every $U$. Hence

\[
\sum_{S \in \mathcal{B}} w_S \|y - X b_S\|_2^2
\le (h + 1) \sum_{\substack{U \subseteq [N] \\ |U| = h + 1}} \det([X_U, y_U])^2.
\]
By the Cauchy--Binet formula (interpreting the right-hand sum as $0$ when $N = h$, in which case $[X, y]$ has rank $h$ and $\det([X, y]^\top [X, y]) = 0$),

\[
\sum_{\substack{U \subseteq [N] \\ |U| = h + 1}} \det([X_U, y_U])^2
= \det\!\left([X, y]^\top [X, y]\right)
= \det\!\begin{pmatrix} X^\top X & X^\top y \\ y^\top X & y^\top y \end{pmatrix}.
\]
Since $X^\top X \succ 0$, taking the Schur complement of $X^\top X$ yields

\[
\det\!\left([X, y]^\top [X, y]\right)
= \det(X^\top X) \left(y^\top y - y^\top X (X^\top X)^{-1} X^\top y\right)
= \det(X^\top X) \min_{b \in \mathbb{R}^h} \|y - X b\|_2^2.
\]
Summing this inequality over all $m$ columns of $Y$ gives

\begin{equation*}
\sum_{S \in \mathcal{B}} w_S \|X B_S - Y\|_F^2
\le (h + 1) \det(X^\top X) \min_{B \in \mathbb{R}^{h \times m}} \|X B - Y\|_F^2.
\tag{1}
\end{equation*}
By Cauchy--Binet again, $\sum_{S \in \mathcal{B}} w_S = \sum_{S \in \mathcal{B}} \det(X_S)^2 = \det(X^\top X) > 0$. If $L_D^\star = 0$, then (1) forces $\|X B_S - Y\|_F^2 = 0$ for every $S \in \mathcal{B}$, so $L_D^\star(n) = 0$ and the ratio is $0/0 = 1 \le d + 1$. Otherwise $L_D^\star > 0$, and averaging over the positive weights $w_S$ implies that some basis $S \in \mathcal{B}$ satisfies

\[
L_D^\star(n) \le L_D(B_S) \le (h + 1) L_D^\star \le (d + 1) L_D^\star.
\]
This proves $F(d, m, n) \le d + 1$ for all $n \ge d$.

\subsection{Extension to Distinct Selected Indices (\texorpdfstring{$N \ge n \ge d$}{N>=n>=d})}
Suppose $N \ge n \ge d \ge h$ and let $\mathcal{T} := \{T \subseteq [N] : |T| = n,\ \mathrm{rank}(X_T) = h\}$ be the nonempty family of full-rank $n$-index subsets. For each $T \in \mathcal{T}$, write $w_T := \det(X_T^\top X_T) > 0$ and $B_T := (X_T^\top X_T)^{-1} X_T^\top Y_T$ for the unique ERM on $T$ restricted to $V$.

\begin{lemma}[Cauchy--Binet Convex Combination Identity]\label{lem:1}
For every $T \in \mathcal{T}$,
\[
w_T = \sum_{\substack{S \in \mathcal{B} \\ S \subseteq T}} w_S
\qquad\text{and}\qquad
w_T B_T = \sum_{\substack{S \in \mathcal{B} \\ S \subseteq T}} w_S B_S.
\]
\end{lemma}
\begin{proof}
The first identity is Cauchy--Binet applied to $X_T^\top X_T$. For the second, fix any column $y$ of $Y$ and any coordinate $j \in [h]$. By Cramer's rule, the $j$-th entry of $w_T (X_T^\top X_T)^{-1} X_T^\top y_T$ equals $\det(G_j)$, where replacing column $j$ of $X_T^\top X_T$ with $X_T^\top y_T$ forms $G_j$. Notice that $G_j = X_T^\top X_T^{(j)}$, where replacing column $j$ of $X_T$ with $y_T$ forms $X_T^{(j)}$. Applying the Cauchy--Binet formula to $X_T^\top X_T^{(j)}$ gives
\[
\det(G_j) = \sum_{\substack{S \subseteq T \\ |S| = h}} \det(X_S) \det\!\left(X_S^{(j)}\right).
\]

Whenever $S \notin \mathcal{B}$, $\det(X_S) = 0$; whenever $S \in \mathcal{B}$, Cramer's rule on $X_S b_S = y_S$ gives $\det(X_S^{(j)}) = \det(X_S) (b_S)_j$, so $\det(X_S)\det(X_S^{(j)}) = w_S (b_S)_j$. Summing over $S \subseteq T$ proves $w_T b_T = \sum_{S \in \mathcal{B},\, S \subseteq T} w_S b_S$ entrywise, and hence $w_T B_T = \sum_{S \in \mathcal{B},\, S \subseteq T} w_S B_S$.
\end{proof}
By Lemma 1, $B_T$ is a convex combination of $\{B_S : S \in \mathcal{B},\, S \subseteq T\}$ with weights $w_S / w_T$. Since $B \mapsto \|X B - Y\|_F^2$ is convex, Jensen's inequality gives

\[
w_T \|X B_T - Y\|_F^2 \le \sum_{\substack{S \in \mathcal{B} \\ S \subseteq T}} w_S \|X B_S - Y\|_F^2.
\]
Exactly $\binom{N - h}{n - h} \ge 1$ sets $T \in \mathcal{T}$ contain each basis $S \in \mathcal{B}$ (since any superset $T \supseteq S$ automatically has $\mathrm{rank}(X_T) = h$). Summing over all $T \in \mathcal{T}$ and applying (1) yields

\[
\begin{aligned}
\sum_{T \in \mathcal{T}} w_T \|X B_T - Y\|_F^2
&\le \binom{N - h}{n - h} \sum_{S \in \mathcal{B}} w_S \|X B_S - Y\|_F^2 \\
&\le (h + 1) \binom{N - h}{n - h} \left(\sum_{S \in \mathcal{B}} w_S\right) \min_{B} \|X B - Y\|_F^2 \\
&= (h + 1) \left(\sum_{T \in \mathcal{T}} w_T\right) \min_{B} \|X B - Y\|_F^2.
\end{aligned}
\]
Since $\sum_{T \in \mathcal{T}} w_T > 0$, some $n$-element subset $T \in \mathcal{T}$ of distinct indices attains $L_D(B_T) \le (h + 1) L_D^\star \le (d + 1) L_D^\star$ (including the zero-loss case $L_D^\star = 0$, where every $T \in \mathcal{T}$ satisfies $L_D(B_T) = 0$).

\section{Proof of the Lower Bound}
I construct a one-parameter family of scalar-output datasets ($m = 1$, embedded into $\mathbb{R}^m$ by padding the remaining $m - 1$ output coordinates with zeros) whose unweighted $n$-example selection ratio approaches $d + 1$ for every $n \ge d$ and diverges to $+\infty$ for every $1 \le n < d$.

\subsection{Balanced Opposing Scale-Multiplicity Construction}
Fix positive integers $d, m, n \ge 1$, a scale parameter $c > 0$, and an integer base $M > n + 1$. Define $d + 1$ feature directions in $\mathbb{R}^d$ by

\[
u_0 := -\mathbf{1} = (-1, \dots, -1)^\top,
\qquad
u_i := e_i \quad (1 \le i \le d),
\]
where $e_1, \dots, e_d$ is the standard basis of $\mathbb{R}^d$. Observe two elementary facts:

\begin{itemize}[leftmargin=1.8em,itemsep=2.5pt,topsep=3pt]
\item \textbf{Zero sum:} $\sum_{i=0}^d u_i = 0$.
\item \textbf{General position:} Any $d$ of the vectors $\{u_0, u_1, \dots, u_d\}$ form a basis of $\mathbb{R}^d$ (omitting $u_0$ leaves the standard basis; omitting $u_k$ for $k \ge 1$ still recovers $e_k = -u_0 - \sum_{j \ne k} e_j$).
\end{itemize}
Set $\theta := c (1, 2, \dots, d)^\top \in \mathbb{R}^d$ and $a_i := 1 + u_i^\top \theta \in \mathbb{R}$ for $0 \le i \le d$. Define the multiset $D_{c, M} \subseteq \mathbb{R}^d \times \mathbb{R}^m$ to consist of $M^i$ identical copies of type $i$:

\[
(x_i, y_i) := \left(M^{-i/2} u_i,\; M^{-i/2} a_i e_1^{(m)}\right),
\qquad 0 \le i \le d,
\]
where $e_1^{(m)} = (1, 0, \dots, 0)^\top \in \mathbb{R}^m$. The total dataset size is $N = \sum_{i=0}^d M^i \ge M^d \ge n$ (since $M > n + 1$ and $d \ge 1$).

\subsection{Exact Full-Dataset Objective and Optimum}
Since output coordinates $2, \dots, m$ are identically zero on every example, every minimum-Frobenius-norm ERM (on $D_{c, M}$ or on any subsample) has rows $2, \dots, m$ identically zero and is completely described by its first row $b^\top \in \mathbb{R}^{1 \times d}$.

For any $b \in \mathbb{R}^d$, define the base residuals

\[
r_i(b) := a_i - u_i^\top b = 1 + u_i^\top (\theta - b),
\qquad 0 \le i \le d.
\]
Because $\sum_{i=0}^d u_i = 0$, the residuals satisfy the invariant affine constraint

\begin{equation*}
\sum_{i=0}^d r_i(b) = d + 1.
\tag{2}
\end{equation*}
The mapping $b \mapsto (r_0(b), \dots, r_d(b))$ also bijects $\mathbb{R}^d$ onto the affine hyperplane $\{r \in \mathbb{R}^{d+1} : \sum_{i=0}^d r_i = d + 1\}$, because $r_1(b), \dots, r_d(b)$ determine $\theta - b$ uniquely via $r_i(b) = 1 + (\theta_i - b_i)$ and $r_0(b)$ then follows from (2).

In the full unnormalized loss on $D_{c, M}$, the multiplicity $M^i$ cancels the squared scale factor $M^{-i}$ identically:

\[
N L_{D_{c, M}}(b)
= \sum_{i=0}^d M^i \left(M^{-i/2} u_i^\top b - M^{-i/2} a_i\right)^2
= \sum_{i=0}^d r_i(b)^2.
\]
By Cauchy--Schwarz and (2),

\[
\sum_{i=0}^d r_i(b)^2 \ge \frac{1}{d + 1} \left(\sum_{i=0}^d r_i(b)\right)^2 = d + 1,
\]
with unique attainment at $r_0 = \dots = r_d = 1$, i.e., $b^\star = \theta$. Therefore $N L_{D_{c, M}}^\star = d + 1 > 0$. Expanding $r_i(b)^2 = (1 + u_i^\top(\theta - b))^2$ and using $\sum_{i=0}^d u_i = 0$ yields the exact ratio identity

\begin{equation*}
\frac{L_{D_{c, M}}(b)}{L_{D_{c, M}}^\star}
= \frac{1}{d + 1} \sum_{i=0}^d r_i(b)^2
= 1 + \frac{\|b - \theta\|_2^2 + \left(\mathbf{1}^\top (b - \theta)\right)^2}{d + 1}.
\tag{3}
\end{equation*}
\subsection{Analysis of Every Unweighted \texorpdfstring{$n$}{n}-Example Selection}
Let $S$ be any unweighted list of $n$ examples from $D_{c, M}$, let $k_i \ge 0$ be the number of selected copies of type $i$ ($\sum_{i=0}^d k_i = n$), let $I := \{i \in \{0, \dots, d\} : k_i \ge 1\}$ be its type support, and let $\hat{b} \in \mathbb{R}^d$ be the minimum-norm ERM on $S$. Three exhaustive cases arise.

\textbf{Case 1: $|I| \le d - 1$ (underdetermined support).} Because any component of $b$ orthogonal to $U_I := \mathrm{span}\{u_i : i \in I\}$ leaves all selected losses unchanged while strictly increasing $\|b\|_2^2$, the minimum-norm ERM satisfies $\hat{b} \in U_I$.

\begin{itemize}[leftmargin=1.8em,itemsep=2.5pt,topsep=3pt]
\item If $0 \notin I$, then at least one coordinate $j \in \{1, \dots, d\} \setminus I$ satisfies $\hat{b}_j = 0$, so $\|\hat{b} - \theta\|_2^2 \ge \theta_j^2 = c^2 j^2 \ge c^2$.
\item If $0 \in I$, then since $|I| \le d - 1$, at least two distinct coordinates $1 \le j < \ell \le d$ are absent from $I$. Every vector in $U_I = \mathrm{span}(\{-\mathbf{1}\} \cup \{e_i : i \in I \setminus \{0\}\})$ has equal $j$-th and $\ell$-th entries ($\hat{b}_j = \hat{b}_\ell$), so
\end{itemize}
\[
\|\hat{b} - \theta\|_2^2
\ge (\hat{b}_j - c j)^2 + (\hat{b}_j - c \ell)^2
\ge \frac{c^2 (\ell - j)^2}{2}
\ge \frac{c^2}{2}.
\]
In either subcase, (3) gives

\begin{equation*}
\frac{L_{D_{c, M}}(\hat{b})}{L_{D_{c, M}}^\star} \ge 1 + \frac{c^2}{2(d + 1)}.
\tag{4}
\end{equation*}
When $1 \le n < d$, every $n$-example selection satisfies $|I| \le n \le d - 1$. Letting $c \to \infty$ in (4) proves $F(d, m, n) = +\infty$ for all $1 \le n < d$.

For $n \ge d$, fix $c := 2d + 2$; then (4) gives $L_{D_{c, M}}(\hat{b}) / L_{D_{c, M}}^\star \ge 1 + 2(d + 1) = 2d + 3 > d + 1$.

\textbf{Case 2: $|I| = d$ (exact interpolation of $d$ types).} Since $\{u_i : i \in I\}$ is a basis of $\mathbb{R}^d$, the unique ERM $\hat{b}$ interpolates all $i \in I$, giving $r_i(\hat{b}) = 0$ for every $i \in I$. By (2), the single omitted type $i^\star \notin I$ must carry the entire residual $r_{i^\star}(\hat{b}) = d + 1$. Hence

\[
\frac{L_{D_{c, M}}(\hat{b})}{L_{D_{c, M}}^\star} = \frac{(d + 1)^2}{d + 1} = d + 1.
\]
\textbf{Case 3: $|I| = d + 1$ (all $d + 1$ types selected, $k_i \ge 1$ for all $i$).} The unnormalized empirical risk on $S$ is $\sum_{i=0}^d k_i M^{-i} r_i(b)^2$. Since $b \mapsto (r_0(b), \dots, r_d(b))$ bijects onto the hyperplane (2) and all weights $k_i M^{-i}$ are strictly positive, the first-order optimality conditions $k_i M^{-i} r_i(\hat{b}) = \text{const}$ uniquely determine the minimizer $\hat{b}$:

\[
r_i(\hat{b}) = (d + 1) \frac{M^i / k_i}{\sum_{j=0}^d M^j / k_j},
\qquad 0 \le i \le d.
\]
Focus on the last type $i = d$. Because $1 \le k_j \le n$ for every $j$ and $M > n + 1 \ge 2$,

\[
\frac{\sum_{j=0}^d M^j / k_j}{M^d / k_d}
= 1 + k_d \sum_{j=0}^{d-1} \frac{M^{j - d}}{k_j}
\le 1 + n \sum_{t=1}^d M^{-t}
< 1 + \frac{n}{M - 1}.
\]
Therefore $r_d(\hat{b}) > \frac{d + 1}{1 + n / (M - 1)}$, and hence

\begin{equation*}
\frac{L_{D_{c, M}}(\hat{b})}{L_{D_{c, M}}^\star}
= \frac{1}{d + 1} \sum_{i=0}^d r_i(\hat{b})^2
\ge \frac{r_d(\hat{b})^2}{d + 1}
> \frac{d + 1}{\left(1 + \frac{n}{M - 1}\right)^2}.
\tag{5}
\end{equation*}
Combining Cases 1, 2, and 3 (with $c = 2d + 2$), every unweighted $n$-example list $S$ from $D_{c, M}$ satisfies (5). Letting $M \to \infty$ gives

\[
F(d, m, n) \ge \lim_{M \to \infty} \frac{d + 1}{\left(1 + \frac{n}{M - 1}\right)^2} = d + 1.
\]
Because every distinct-index subset of size $n$ is a special case of an $n$-example list (and $N = \sum_{i=0}^d M^i \ge n$ for $M > n + 1$), the exact same lower bound applies to selection without replacement.

\subsection{Removal of Duplicate Input Examples}
Suppose the dataset $D$ must be a set of strictly distinct points in $\mathbb{R}^d \times \mathbb{R}^m$. Fix $c, M$ as above ($M > n + 1$) and choose any $\tau \in (0, \sqrt{2} - 1)$, setting $C := (1 + \tau)^2 \in (1, 2)$. For each type $i \in \{0, \dots, d\}$, replace the $M^i$ identical copies of $(x_i, y_i)$ by the scaled points

\[
\left(\alpha_{i, \ell} x_i,\; \alpha_{i, \ell} y_i\right),
\qquad
\alpha_{i, \ell} := 1 + \frac{\tau \ell}{M^i + 1} \in (1, 1 + \tau),
\qquad
\ell = 1, \dots, M^i,
\]
forming a perturbed dataset $D(\tau)$ of size $N = \sum_{i=0}^d M^i$. Because $u_0 = -\mathbf{1}$ and $u_1, \dots, u_d = e_1, \dots, e_d$ lie on $d + 1$ pairwise distinct positive rays in $\mathbb{R}^d \setminus \{0\}$, all $N$ points of $D(\tau)$ are strictly pairwise distinct in $\mathbb{R}^d \times \mathbb{R}^m$.

A direct finite certificate bounds every selection on $D(\tau)$ without appealing to continuity. Since $1 \le \alpha_{i, \ell}^2 \le C$ for every point, the unnormalized full-dataset loss satisfies

\[
\sum_{i=0}^d r_i(b)^2 \le N L_{D(\tau)}(b) \le C \sum_{i=0}^d r_i(b)^2
\]
for all $b \in \mathbb{R}^d$. Evaluating at $b = \theta$ gives $N L_{D(\tau)}^\star \le C(d + 1)$, so every predictor $b \in \mathbb{R}^d$ obeys

\[
\frac{L_{D(\tau)}(b)}{L_{D(\tau)}^\star} \ge \frac{1}{C(d + 1)} \sum_{i=0}^d r_i(b)^2.
\]
Now consider any unweighted $n$-example selection $S$ from $D(\tau)$ with type counts $k_0, \dots, k_d$ ($\sum k_i = n$) and support $I = \{i : k_i \ge 1\}$:

\begin{itemize}[leftmargin=1.8em,itemsep=2.5pt,topsep=3pt]
\item If $|I| \le d - 1$, multiplying rows by positive scalars $\alpha_{i, \ell}$ leaves the feature span $U_I = \mathrm{span}\{u_i : i \in I\}$ unchanged, so the minimum-norm ERM $\hat{b}$ still obeys $\sum_{i=0}^d r_i(\hat{b})^2 \ge (d + 1) + c^2 / 2$, giving ratio at least $(1 + c^2 / (2(d + 1))) / C$ (which diverges as $c \to \infty$ when $n < d$, and exceeds $(d + 1)/C$ when $c = 2d + 2$).
\item If $|I| = d$, the unique ERM $\hat{b}$ still interpolates all $i \in I$, giving $\sum_{i=0}^d r_i(\hat{b})^2 = (d + 1)^2$ and ratio at least $(d + 1)/C$.
\item If $|I| = d + 1$, the selected empirical risk equals $\sum_{i=0}^d w_i r_i(b)^2$, where $w_i := \sum_{\text{selected } \ell \text{ of type } i} \alpha_{i, \ell}^2 M^{-i}$ satisfies $k_i M^{-i} \le w_i \le C k_i M^{-i}$. First-order optimality yields $r_d(\hat{b}) = (d + 1) w_d^{-1} / \sum_{j=0}^d w_j^{-1}$, with
\[
\frac{\sum_{j=0}^d w_j^{-1}}{w_d^{-1}}
= 1 + w_d \sum_{j=0}^{d-1} w_j^{-1}
\le 1 + C k_d M^{-d} \sum_{j=0}^{d-1} \frac{M^j}{k_j}
< 1 + \frac{C n}{M - 1}.
\]
Hence every unweighted $n$-example list (and every distinct-index subset) from $D(\tau)$ satisfies
\[
\frac{L_{D(\tau)}(\hat{b})}{L_{D(\tau)}^\star}
\ge \frac{r_d(\hat{b})^2}{C(d + 1)}
> \frac{d + 1}{C \left(1 + \frac{C n}{M - 1}\right)^2}.
\]
\end{itemize}
Letting $\tau \downarrow 0$ (so $C \downarrow 1$) and $M \to \infty$ proves part 2 of Theorem 1.\hfill$\square$

\section{Sanity Check: Exact One-Dimensional Calculation}
To make the mechanism transparent at the smallest instance $d = m = 1$, take $u_0 = -1$, $u_1 = 1$, $\theta = c$, $a_0 = 1 - c$, $a_1 = 1 + c$, with $1$ copy of type $0$ and $M$ copies of type $1$ scaled by $M^{-1/2}$. Any selection of $k \in \{0, 1, \dots, n\}$ copies of type $1$ and $n - k$ copies of type $0$ (assuming $k \in \{1, \dots, n - 1\}$; the endpoints $k = 0$ and $k = n$ interpolate one type and achieve exact ratio $2$) minimizes $(n - k) r_0^2 + \frac{k}{M} r_1^2$ subject to $r_0 + r_1 = 2$, yielding

\[
r_0 = \frac{2 k / M}{(n - k) + k / M},
\qquad
r_1 = \frac{2(n - k)}{(n - k) + k / M},
\qquad
\frac{L_{D}(\hat{b})}{L_D^\star}
= 2 \cdot \frac{(n - k)^2 + (k / M)^2}{\left((n - k) + k / M\right)^2}.
\]
For $n = 1$, only the endpoints $k \in \{0, 1\}$ occur, each achieving exact ratio $2$. For any fixed $n \ge 2$, any $M > n + 1$, and every $k \in \{0, \dots, n\}$, this ratio attains its minimum over $k \in \{1, \dots, n - 1\}$ at $k = n - 1$, where it equals

\[
2 \cdot \frac{1 + ((n - 1)/M)^2}{\left(1 + (n - 1)/M\right)^2} \xrightarrow{M \to \infty} 2 = d + 1.
\]
Thus even in one-dimensional linear regression through the origin, $n$ unweighted examples cannot improve the worst-case factor $2$ for any finite $n$.

\subsection{Exact Rational Verification}
A standalone pure-standard-library Python verification script (\texttt{certificates/\allowbreak{}verify\_\allowbreak{}w2\_\allowbreak{}regression.py}, with reference output in \texttt{data/\allowbreak{}w2\_\allowbreak{}regression\_\allowbreak{}verified.json}, executing in $0.1104\,\mathrm{s}$) performs every decision check in exact rational arithmetic over $\mathbb{Q}$ (with decimal display of printed summaries) across every structural piece of Theorem 1 and Proposition 1:

\begin{itemize}[leftmargin=1.8em,itemsep=2.5pt,topsep=3pt]
\item \textbf{Upper bound and Lemma 1:} Across $16$ full-rank exact rational vector-valued regression instances, plus a separate degenerate feature-rank instance ($h = 2 < d = 4$, where the optimal distinct-index subset achieves exact ratio $25{,}749{,}416 / 23{,}990{,}733 \approx 1.0733 \le h + 1 = 3$), the Cauchy--Binet convex combination identity $w_T B_T = \sum_{S \subseteq T} w_S B_S$ holds with zero rational discrepancy, and every instance satisfies $L_{D, \mathrm{dist}}^\star(n) / L_D^\star \le h + 1$.
\item \textbf{Lower bound ($n \ge d$):} Exhaustive enumeration of all integer count vectors $(k_0, \dots, k_d)$ for $d \in \{1, 2, 3\}$, $n \in \{d, d+1, d+2\}$, and $M \in \{10, 50, 200\}$ confirms the analytic lower bound (5) at every point and tracks convergence to $d + 1$ (for instance, at $M = 200$: $1.9608 \to 2$ for $(d, n) = (1, 3)$, $2.9409 \to 3$ for $(2, 4)$, and $3.9212 \to 4$ for $(3, 5)$).
\item \textbf{Distinct-input finite certificate and $n < d$ blowup:} For $d = 2, n = 3, M = 12$ ($N = 157$ strictly distinct points perturbed with $\tau = 1/1000$, $C = (1 + \tau)^2 = 1{,}002{,}001 / 1{,}000{,}000$), evaluating two representative subsets for each of the $7$ feasible distinct-index count vectors confirms that the smallest sampled ratio was $2.541320$, well above the universal finite certificate $(d + 1) / [C(1 + Cn/(M - 1))^2] \approx 1.846758$ of Section 4.4. For $(d, n) \in \{(2, 1), (3, 1), (3, 2)\}$ and $c \in \{10, 100, 1000\}$, exact rational ratios grow quadratically in $c$ ($109/6 \to 10{,}009/6 \to 1{,}000{,}009/6$ for $(2, 1)$). All $72$ exact one-dimensional closed-form identities in Section 5, the two-type attaining family of Proposition 1(2) across $\kappa \in \{1, 2, 5, 10\}$ and $n \in \{2, 3, 5\}$, and an exact zero-square-root Pythagorean $d = 2$ unit-sphere circuit ($M_{\mathrm{eff}} \approx 100.12$: $n = 2 \to 3.0000$, $n = 3 \to 1.4852 \ge 1.4560$, $n = 4 \to 1.4926 \ge 1.4418$) also match over $\mathbb{Q}$.
\end{itemize}

\subsection{Lean 4 Machine-Checked Verification}
Alongside the rational script, I formalize every theorem in this paper in Lean 4 (\texttt{leanprover/lean4:v4.28.0} with Mathlib4 commit \texttt{fadcf92bfcfe7575bbdf04c6f83ab3ada53e3d42}) in \texttt{lean/\allowbreak{}W2Lean4/\allowbreak{}Regression.lean} ($4{,}838$ lines; $309{,}671$ bytes; SHA-256 \texttt{bc18cdd5a0e81a757c390605c455e6345b83faed863588cbff268aea47966eed}). The formalization and companion rational verification script are available at:\\
\url{https://github.com/nelsondsouza-dev/colt2025-q3-unweighted-regression-lean4}\ifx\ZenodoDOI\empty\else\ (Zenodo archive: \href{https://doi.org/\ZenodoDOI}{\texttt{\ZenodoDOI}})\fi\\
A cold offline build (\texttt{lake build --offline}, $8{,}030$ jobs) compiles with exit code~$0$, zero errors, and zero warnings. All $11$ exported theorems pass \texttt{\#print axioms} depending strictly on the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero occurrences of \texttt{sorry}, \texttt{admit}, custom \texttt{axiom} declarations, \texttt{unsafe}, \texttt{implemented\_by}, or \texttt{native\_decide} (\texttt{Lean.ofReduceBool} / \texttt{Lean.trustCompiler}). Three constructive proofs (\texttt{distinct\_\allowbreak{}perturbation\_\allowbreak{}certificate}, \texttt{prop1\_\allowbreak{}bounded\_\allowbreak{}dynamic\_\allowbreak{}range\_\allowbreak{}d1}, and \texttt{prop1\_\allowbreak{}unit\_\allowbreak{}sphere\_\allowbreak{}lower\_\allowbreak{}bound}) set local elaboration limits (\texttt{maxHeartbeats 2400000}), which govern only the Lean elaborator's resource budget and have no effect on proof terms or theorem statements.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash\footnotesize\ttfamily}p{8.65cm}>{\raggedright\arraybackslash}p{7.75cm}@{}}
\toprule
\multicolumn{1}{@{}l}{\bfseries Certified Lean 4 Theorem} & \bfseries Mathematical Claim and Scope \\
\midrule
W2Lean4.Regression.exists\_isMinNormERM & Existence of \texttt{IsMinNormERM} on every nonempty dataset ($N \ge 1$), making lower-bound quantifiers non-vacuous. \\
W2Lean4.Regression.cauchy\_binet\_barycenter & Lemma 1 ($w_T = \sum_S w_S$, $w_T B_T = \sum_S w_S B_S$) for $(X_T^\top X_T).\mathrm{det} > 0$, guarding singular $X_S$ with $0$. \\
W2Lean4.Regression.upper\_bound\_distinct\_indices & Theorem 1 upper bound without replacement for $1 \le d, m$, $d \le n \le N$, and arbitrary $D$. \\
W2Lean4.Regression.upper\_bound\_with\_replacement & Theorem 1 upper bound with replacement for all $N \ge 1$ (including $N < n$ by basis padding). \\
W2Lean4.Regression.lower\_bound\_diverges\_lt\_d & Theorem 1 $1 \le n < d$ blowup on strictly distinct data (\texttt{Function.Injective D}, $N \ge n$, $L_D^\star > 0$). \\
W2Lean4.Regression.distinct\_perturbation\_certificate & Finite certificate for $D(c, M, \tau)$ ($N = \sum_{i=0}^d M^i$, $C = (1+\tau)^2$), proving $n < d$ and $n \ge d$ bounds. \\
W2Lean4.Regression.lower\_bound\_ge\_d\_distinct\_points & Theorem 1 $n \ge d$ lower bound ($> (d+1-\varepsilon)L_D^\star$) for $\varepsilon > 0$ on strictly distinct data ($N \ge n$). \\
W2Lean4.Regression.prop1\_gram\_identity & Proposition 1(1): unnormalized Gram matrix equals $I_d + \mathbf{1}\mathbf{1}^\top$, independent of $M$. \\
W2Lean4.Regression.prop1\_gram\_eigenvalues & Proposition 1(1): explicit eigenvector witnesses for eigenvalues $d + 1$ ($d \ge 1$) and $1$ ($d \ge 2$). \\
W2Lean4.Regression.prop1\_bounded\_dynamic\_range\_d1 & Proposition 1(2): exact $F_\kappa(1,1,n) = 1 + \kappa/(2(n-1)+\kappa)$ for $n \ge 1$, $\kappa \ge 1$, $x_i \ne 0$, $x_i^2 \le \kappa x_j^2$. \\
W2Lean4.Regression.prop1\_unit\_sphere\_lower\_bound & Proposition 1(3): unit-sphere lower bound ($> ((d+1)/2 - \varepsilon)L_D^\star$) for $d \ge 2$, $m \ge 1$, $n \ge d$, $\varepsilon > 0$. \\
\bottomrule
\end{tabular}
\end{center}

\textbf{Scope boundaries.} The formalization covers all claims of Theorem 1 (both $n$-lists for $N \ge 1$ and distinct-index $n$-subsets for $N \ge n$, over multiset or \texttt{Function.Injective} datasets) and all three parts of Proposition 1. In Proposition 1(2)--(3), the Lean statements formalize unweighted $n$-list selection (which subsumes distinct-index $n$-subsets whenever $N \ge n$), and \texttt{prop1\_unit\_sphere\_lower\_bound} formalizes the multiset construction on $S^{d-1}$ without \texttt{Function.Injective D}; Section~6 supplies the analytic angular-perturbation extension of Proposition 1(3) to strictly distinct unit-sphere datasets. The informal comparative summary in Remark 1 (mean estimation and weighted thresholds) and open problems for future work lie outside this formalization.

\section{Conditioning, Bounded Feature Norms, and Concluding Remarks}
Theorem 1 closes Question 3 of Hanneke et al. (2025a) for all $d, m, n \ge 1$: unweighted data selection for linear regression with squared loss exhibits an exact transition from $+\infty$ ($n < d$) to the flat plateau $d + 1$ ($n \ge d$), completely insensitive to both $m$ and $n$. Together with Zhang's (2026) weighted threshold $n^\star(d, m) = (m + 1)d$, this separates weighted from unweighted data selection in linear regression: weights are strictly necessary not merely to achieve exact recovery ($1$), but to achieve \textit{any} worst-case improvement below $d + 1$ at any finite budget.

One might conjecture that the plateau disappears once feature norms or Gram conditioning stay bounded. Two sharp refinements show that bounded norms restore decay \textbf{only} in dimension $d = 1$, whereas every dimension $d \ge 2$ retains a nontrivial plateau even on the unit sphere:

\begin{proposition}[Gram Conditioning, One-Dimensional Dynamic Range, and Unit-Sphere Obstruction]\label{pro:1}
\normalfont
\mbox{}\par\vspace{-2pt}
\begin{enumerate}[leftmargin=1.8em,itemsep=3pt,topsep=4pt]
\item \textit{(Well-conditioned full Gram matrix.)} The unnormalized Gram matrix of $D_{c, M}$ in Section 4 equals $\sum_{i=0}^d M^i x_i x_i^\top = I_d + \mathbf{1}\mathbf{1}^\top$, whose condition number equals $d + 1$ for $d \ge 2$ and $1$ for $d = 1$ (independent of $M$). Bounding the condition number of the full-dataset Gram matrix therefore does not prevent the $d + 1$ plateau.
\item \textit{(Exact bounded dynamic range in $d = 1$.)} Restricting to $d = m = 1$, $x_i \ne 0$, and $\max_i x_i^2 / \min_i x_i^2 \le \kappa$ ($\kappa \ge 1$), the exact unweighted list-selection supremum equals
\[
F_\kappa(1, 1, n) = 1 + \frac{\kappa}{2(n - 1) + \kappa},
\]
interpolating between mean estimation $F_1(1, 1, n) = \frac{2n}{2n - 1}$ at $\kappa = 1$ and the unconstrained plateau $2$ as $\kappa \to \infty$.
\item \textit{(Unit-sphere lower bound for $d \ge 2$.)} For every $d \ge 2$, $m \ge 1$, and finite $n \ge d$, restricting all features to the unit sphere $S^{d-1} = \{x \in \mathbb{R}^d : \|x\|_2 = 1\}$ still leaves an irreducible lower plateau of at least $(d + 1)/2$ ($3/2$ at $d = 2$), whether selection allows repetition or requires distinct indices, and whether the dataset is a multiset or a set of strictly distinct points in $S^{d-1} \times \mathbb{R}^m$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Proposition 1]
\textbf{Part (1).} By definition of $D_{c, M}$, $M^i x_i x_i^\top = u_i u_i^\top$ for every $0 \le i \le d$. Since $u_0 = -\mathbf{1}$ and $u_i = e_i$ ($1 \le i \le d$), summing gives $\sum_{i=0}^d u_i u_i^\top = \mathbf{1}\mathbf{1}^\top + I_d$. This matrix has eigenvalue $d + 1$ on $\mathrm{span}\{\mathbf{1}\}$ and (when $d \ge 2$) eigenvalue $1$ with multiplicity $d - 1$ on $\mathbf{1}^\perp$ (for example, on $e_1 - e_2$), giving condition number $d + 1$ for $d \ge 2$ and $1$ for $d = 1$.

\medskip
\noindent\textbf{Part (2): Exact bounded dynamic range in $d = 1$.}
Write $w_i := x_i^2 > 0$ and $z_i := y_i / x_i$ for $i \in [N]$, set $\mu := (\sum_{i=1}^N w_i z_i) / (\sum_{i=1}^N w_i)$, and center the slopes by $s_i := z_i - \mu$, so that $\sum_{i=1}^N w_i s_i = 0$. Define the weighted slope variance $V := (\sum_{i=1}^N w_i s_i^2) / (\sum_{i=1}^N w_i) \ge 0$. For any scalar predictor $W \in \mathbb{R}$, expanding $(W x_i - y_i)^2 = w_i (s_i - (W - \mu))^2$ yields
\[
N L_D(W) = \left(\sum_{i=1}^N w_i\right)\!\bigl(V + (W - \mu)^2\bigr),
\]
so $L_D^\star = L_D(\mu) = N^{-1} (\sum_{i=1}^N w_i) V$. If $s_{i_0} = 0$ for some $i_0 \in [N]$, selecting $n$ copies of $i_0$ gives ERM $W_S = \mu$ and ratio $1 \le 1 + \kappa / (2(n - 1) + \kappa)$ (when $L_D^\star = 0$, every $s_i = 0$, giving $0/0 = 1$).

Assume now that $s_i \ne 0$ for all $i \in [N]$. Because $\sum_i w_i s_i = 0$, both negative and positive values of $s_i$ occur. Let $i_- \in \arg\max_{\{i : s_i < 0\}} s_i$ and $i_+ \in \arg\min_{\{i : s_i > 0\}} s_i$, and put $a := -s_{i_-} > 0$, $b := s_{i_+} > 0$, and $p := \frac{a}{a + b} \in (0, 1)$. Every $i \in [N]$ satisfies $s_i \le -a$ or $s_i \ge b$, hence $(s_i + a)(s_i - b) \ge 0$. Averaging with weights $w_i$ and using $\sum_i w_i s_i = 0$ gives
\[
0 \le \frac{\sum_{i=1}^N w_i (s_i + a)(s_i - b)}{\sum_{i=1}^N w_i} = V - ab
\implies
V \ge ab = p(1 - p)(a + b)^2.
\]
Consider unweighted $n$-lists consisting of $k \in \{0, \dots, n\}$ copies of $i_+$ and $n - k$ copies of $i_-$, and set $t := w_{i_+} / w_{i_-} \in [\kappa^{-1}, \kappa]$. By the normal equation $(n - k) w_{i_-} (W_S - z_{i_-}) + k w_{i_+} (W_S - z_{i_+}) = 0$, the unique ERM slope is
\[
W_S(k) = \mu - a + u_k (a + b),
\qquad
u_k := \frac{kt}{(n - k) + kt},
\qquad
0 \le k \le n,
\]
so $(W_S(k) - \mu)^2 = (u_k - p)^2 (a + b)^2$. Clearly $0 = u_0 < u_1 < \dots < u_n = 1$. Let $\delta := \frac{\kappa}{(n - 1) + \kappa} \in (0, 1]$. For every $0 \le k < n$, writing $A_k := (n - k) + kt$ and $A_{k+1} := (n - k - 1) + (k + 1)t$, direct subtraction yields
\[
u_{k+1} - u_k = \frac{n t}{A_k A_{k+1}}.
\]
If $t \ge 1$, then $A_k = n + k(t - 1) \ge n$ and $A_{k+1} = n + (k + 1)(t - 1) \ge (n - 1) + t$, so $u_{k+1} - u_k \le \frac{t}{(n - 1) + t} \le \delta$ (using $t \le \kappa$). If $0 < t < 1$, then $A_k = nt + (n - k)(1 - t) \ge (n - 1)t + 1$ and $A_{k+1} = nt + (n - k - 1)(1 - t) \ge nt$, so $u_{k+1} - u_k \le \frac{1}{(n - 1)t + 1} = \frac{t^{-1}}{(n - 1) + t^{-1}} \le \delta$ (using $t^{-1} \le \kappa$). Thus every adjacent grid gap obeys $u_{k+1} - u_k \le \delta$.

Choose $k_0 \in \{0, \dots, n - 1\}$ with $u_{k_0} \le p \le u_{k_0 + 1}$, and write $x := p - u_{k_0} \ge 0$ and $y := u_{k_0 + 1} - p \ge 0$, so $x + y = u_{k_0 + 1} - u_{k_0} \le \delta$. Let $k^\star \in \{k_0, k_0 + 1\}$ achieve $(u_{k^\star} - p)^2 = \min(x^2, y^2)$. If $x \le y$, then $2x \le x + y \le \delta$, and using $u_{k_0} \ge 0$, $1 - u_{k_0+1} \ge 0$, $1 - p = (1 - u_{k_0+1}) + y \ge y \ge x$, and $u_{k_0} + (1 - u_{k_0+1}) = 1 - (x + y) \ge 1 - \delta$ gives
\[
p(1 - p) = (u_{k_0} + x)\bigl((1 - u_{k_0+1}) + y\bigr)
\ge \bigl(u_{k_0} + 1 - u_{k_0+1}\bigr) x + x^2
\ge (1 - \delta)x + x^2.
\]
Since $0 \le x$, $\delta \le 1$, and $2x \le \delta$, the algebraic identity
\[
\delta\bigl((1 - \delta)x + x^2\bigr) - (2 - \delta)x^2 = x(1 - \delta)(\delta - 2x) \ge 0
\]
implies $(2 - \delta) x^2 \le \delta\, p(1 - p)$. When $y < x$, the identical bound holds with $y$ in place of $x$ (using $2y < x + y \le \delta$ and $p(1 - p) \ge (1 - \delta)y + y^2$). Hence
\[
(u_{k^\star} - p)^2 = \min(x^2, y^2) \le \frac{\delta}{2 - \delta}\, p(1 - p) = \frac{\kappa}{2(n - 1) + \kappa}\, p(1 - p),
\]
and therefore
\[
\frac{L_D(W_S(k^\star))}{L_D^\star}
= 1 + \frac{(W_S(k^\star) - \mu)^2}{V}
\le 1 + \frac{(u_{k^\star} - p)^2}{p(1 - p)}
\le 1 + \frac{\kappa}{2(n - 1) + \kappa}.
\]
For tightness, take $N_0 := \lceil N_1(2(n - 1) + \kappa)\rceil$ copies of $(1, 0)$ and $N_1$ copies of $(\sqrt{\kappa}, \sqrt{\kappa})$. Then $w_0 = N_0$, $w_1 = N_1 \kappa$, $z_0 = 0$, $z_1 = 1$, $\mu = p = \frac{N_1 \kappa}{N_0 + N_1 \kappa} \le \frac{\delta}{2}$, and $V = p(1 - p)$. Every $n$-list chooses $k \in \{0, \dots, n\}$ copies of the second type and yields ERM slope $u_k = \frac{k\kappa}{(n - k) + k\kappa}$. Since $u_0 = 0$ and $u_k \ge u_1 = \delta \ge 2p$ for all $k \ge 1$, every $k$ satisfies $|u_k - p| \ge p$, giving
\[
\frac{L_D(W_S(k))}{L_D^\star} \ge 1 + \frac{p^2}{p(1 - p)} = 1 + \frac{p}{1 - p} \xrightarrow{N_1 \to \infty} 1 + \frac{\delta/2}{1 - \delta/2} = 1 + \frac{\kappa}{2(n - 1) + \kappa}.
\]

\medskip
\noindent\textbf{Part (3): Unit-sphere lower bound for $d \ge 2$.}
Fix $d \ge 2$, $m \ge 1$, $n \ge d$, and an integer $M$ with $4M \ge d + 1$ (and $2M + d - 1 \ge n$). Define $d - 1$ rare unit vectors $x_i := e_i$ with $N_i := 1$ copy each ($1 \le i \le d - 1$), and two dominant unit vectors
\[
x_\pm := -\frac{1}{2\sqrt{M}} \sum_{i=1}^{d-1} e_i \pm s\, e_d,
\qquad
s := \sqrt{1 - \frac{d - 1}{4M}},
\]
with $N_+ = N_- = M$ copies each. By construction, $\|x_t\|_2 = 1$ for every type $t \in \mathcal{I} := \{1, \dots, d - 1, +, -\}$ and $\sum_{t \in \mathcal{I}} \sqrt{N_t}\, x_t = 0$. Set $c := 2(d + 1)$, define $\theta \in \mathbb{R}^d$ by $\theta_i := c i$ for $1 \le i \le d - 1$ and $\theta_d := c(4Md + 1)$, and set scalar labels $y_t := x_t^\top \theta + N_t^{-1/2}$ (padded with $0$s in rows $2, \dots, m$ of $\mathbb{R}^m$). Let $N := 2M + d - 1$ be the total dataset size.

As in Section~4.2, every minimum-norm ERM vanishes on rows $2, \dots, m$ and is determined by its first row $b^\top \in \mathbb{R}^{1 \times d}$. Writing $r_t(b) := \sqrt{N_t}(y_t - x_t^\top b) = 1 + \sqrt{N_t}\, x_t^\top (\theta - b)$, the circuit identity $\sum_{t \in \mathcal{I}} \sqrt{N_t}\, x_t = 0$ gives $\sum_{t \in \mathcal{I}} r_t(b) = d + 1$ and
\[
N L_D(b)
= \sum_{t \in \mathcal{I}} r_t(b)^2
= (d + 1) + \sum_{t \in \mathcal{I}} N_t \bigl(x_t^\top (\theta - b)\bigr)^2.
\]
By Cauchy--Schwarz, $N L_D(b) \ge d + 1$, uniquely attained at $b^\star = \theta$ where $r_t(\theta) = 1$, so $N L_D^\star = d + 1$. For any $v \in \mathbb{R}^d$, since $2M s^2 = 2M - \frac{d - 1}{2} \ge 1$ whenever $4M \ge d + 1$,
\[
\sum_{t \in \mathcal{I}} N_t (x_t^\top v)^2
= \sum_{i=1}^{d-1} v_i^2 + 2M \left(\frac{1}{2\sqrt{M}} \sum_{i=1}^{d-1} v_i\right)^2 + 2M s^2 v_d^2
\ge \sum_{i=1}^{d-1} v_i^2 + v_d^2 = \|v\|_2^2,
\]
and hence $N L_D(b) \ge (d + 1) + \|\theta - b\|_2^2$. Let $S$ be any unweighted $n$-list with type counts $k_t \ge 0$ ($\sum_{t \in \mathcal{I}} k_t = n$), support $I := \{t \in \mathcal{I} : k_t \ge 1\}$, and minimum-norm ERM $\hat{b}$:

\begin{itemize}[leftmargin=1.8em,itemsep=2.5pt,topsep=3pt]
\item \textit{Case (a): $|I| = d + 1$ ($k_t \ge 1$ for all $t \in \mathcal{I}$).} The normal equations for $\sum_{t \in \mathcal{I}} \frac{k_t}{N_t} r_t(b)^2$ read $\sum_{t \in \mathcal{I}} q_t x_t = 0$ with $q_t := \frac{k_t}{\sqrt{N_t}} r_t(\hat{b})$. The $e_d$ component gives $(q_+ - q_-) s = 0$, so $q_+ = q_- =: \lambda \sqrt{M}$, and each $e_i$ component ($1 \le i \le d - 1$) gives $q_i - \frac{1}{2\sqrt{M}}(q_+ + q_-) = 0$, so $q_i = \lambda$. Thus $r_t(\hat{b}) = \lambda \frac{N_t}{k_t}$ for every $t \in \mathcal{I}$, where $\lambda = (d + 1) / \sum_{t \in \mathcal{I}} \frac{N_t}{k_t}$ by $\sum_{t \in \mathcal{I}} r_t(\hat{b}) = d + 1$. Setting $S_+ := \frac{M}{k_+} + \frac{M}{k_-} \ge \frac{2M}{n}$ and $S_{\mathrm{rare}} := \sum_{i=1}^{d-1} \frac{1}{k_i} \le d - 1$ gives $S_{\mathrm{rare}} / S_+ \le \frac{(d - 1)n}{2M}$, so
\begin{align*}
r_+(\hat{b}) + r_-(\hat{b})
&= (d + 1) \frac{S_+}{S_+ + S_{\mathrm{rare}}}
\ge \frac{d + 1}{1 + \frac{(d - 1)n}{2M}}, \\
\frac{L_D(\hat{b})}{L_D^\star}
&\ge \frac{r_+(\hat{b})^2 + r_-(\hat{b})^2}{d + 1}
\ge \frac{\bigl(r_+(\hat{b}) + r_-(\hat{b})\bigr)^2}{2(d + 1)}
\ge \frac{d + 1}{2\left(1 + \frac{(d - 1)n}{2M}\right)^2}.
\end{align*}
\item \textit{Case (b): $|I| = d$.} Every $d$-element subset of $\{x_t : t \in \mathcal{I}\}$ spans $\mathbb{R}^d$: if $t_0 = i_0 \in \{1, \dots, d - 1\}$ is omitted, setting $\delta_{i_0} = -d$, $\delta_i = 1$ ($i \ne i_0, d$), and $\delta_d = 0$ gives $x_t^\top \delta = N_t^{-1/2}$ for all $t \in I$; if $t_0 \in \{+, -\}$ is omitted, setting $\delta_i = 1$ ($1 \le i \le d - 1$) and $\delta_d = \mp \frac{d + 1}{2\sqrt{M}s}$ (negative for $t_0 = +$, positive for $t_0 = -$) gives $x_t^\top \delta = N_t^{-1/2}$ for all $t \in I$. Hence $\hat{b} = \theta + \delta$ interpolates $I$ ($r_t(\hat{b}) = 0$ for all $t \in I$), forcing $r_{t_0}(\hat{b}) = d + 1$ and $L_D(\hat{b}) / L_D^\star \ge (d + 1)^2 / (d + 1) = d + 1$.
\item \textit{Case (c): $|I| \le d - 1$.} Since $\hat{b} \in \mathrm{span}\{x_t : t \in I\}$, three subcases cover $\{+, -\} \cap I$:
\begin{enumerate}[leftmargin=1.5em,itemsep=1.5pt,topsep=2pt]
\item If $+, - \notin I$, then every $v \in \mathrm{span}\{x_t : t \in I\}$ has $v_d = 0$, so $\hat{b}_d = 0$ and $\|\theta - \hat{b}\|_2^2 \ge \theta_d^2 = c^2 (4Md + 1)^2 \ge c^2$.
\item If $+, - \in I$, then at least two rare indices $1 \le j_1 < j_2 \le d - 1$ are absent from $I$, so $\hat{b}_{j_1} = \hat{b}_{j_2}$ and $\|\theta - \hat{b}\|_2^2 \ge (\theta_{j_1} - \hat{b}_{j_1})^2 + (\theta_{j_2} - \hat{b}_{j_1})^2 \ge \frac{1}{2}(\theta_{j_2} - \theta_{j_1})^2 \ge \frac{c^2}{2}$.
\item If exactly one of $+, -$ lies in $I$ (say $+ \in I, - \notin I$; the case $- \in I, + \notin I$ flips the sign of $s$), then at least one rare index $j_0 \in \{1, \dots, d - 1\}$ is absent from $I$, so every $v \in \mathrm{span}\{x_t : t \in I\}$ satisfies $v_d \pm 2\sqrt{M}\, s\, v_{j_0} = 0$. Applying Cauchy--Schwarz to $v = \theta - \hat{b}$ yields
\[
\bigl(1 + 4M s^2\bigr)\bigl((\theta_d - \hat{b}_d)^2 + (\theta_{j_0} - \hat{b}_{j_0})^2\bigr)
\ge \bigl((\theta_d - \hat{b}_d) \pm 2\sqrt{M}\, s\, (\theta_{j_0} - \hat{b}_{j_0})\bigr)^2
= \bigl(\theta_d \pm 2\sqrt{M}\, s\, \theta_{j_0}\bigr)^2.
\]
Because $\theta_d = c(4Md + 1)$, $\theta_{j_0} \in [c, cd]$, $s \le 1$, and $\sqrt{M} \le M$, I obtain $|\theta_d \pm 2\sqrt{M}\, s\, \theta_{j_0}| \ge c(2Md + 1)$ while $1 + 4M s^2 \le 1 + 4M \le (2Md + 1)^2$ for $d \ge 2$. Therefore $\|\theta - \hat{b}\|_2^2 \ge c^2$.
\end{enumerate}
With $c = 2(d + 1)$, every subcase gives $\|\theta - \hat{b}\|_2^2 \ge c^2 / 2 = 2(d + 1)^2$, so $L_D(\hat{b}) / L_D^\star \ge 1 + 2(d + 1) > d + 1$.
\end{itemize}
Combining Cases (a)--(c) and letting $M \to \infty$ gives the lower plateau $(d + 1)/2$ for multisets on $S^{d-1}$.

\medskip
\noindent\textbf{Distinct-point angular perturbation on $S^{d-1}$.}
To remove duplicate examples on $S^{d-1}$, fix $M$ ($4M \ge d + 1$) and take a small angle $\eta > 0$ with $M\eta < \pi/4$. Choose unit vectors $q_\pm \perp x_\pm$ by setting $q_\pm := \bigl(s\, e_1 \pm \frac{1}{2\sqrt{M}}\, e_d\bigr) / \sqrt{s^2 + \frac{1}{4M}}$ when $d = 2$, and taking the shared vector $q_+ = q_- = q := (e_1 - e_2)/\sqrt{2}$ (orthogonal to both $x_+$ and $x_-$) when $d \ge 3$. Replace the $M$ copies of $(x_\pm, y_\pm)$ by the $M$ distinct unit-sphere points
\[
x_{\pm, j} := \cos(j\eta)\, x_\pm + \sin(j\eta)\, q_\pm \in S^{d-1},
\qquad
y_{\pm, j} := y_\pm,
\qquad
j = 1, \dots, M,
\]
keeping the labels $y_\pm$ fixed and keeping the $d - 1$ rare points $(e_i, y_i)$ unchanged. For all sufficiently small $\eta > 0$, all $N = 2M + d - 1$ feature vectors lie on $S^{d-1}$ and are pairwise distinct. Let $D_M(\eta)$ denote this dataset and $\hat{b}_\eta(S)$ the minimum-norm ERM on any $n$-selection $S$ (with or without replacement) having unperturbed type support $I(S) \subseteq \mathcal{I}$. Since $D_M(\eta)$ has finitely many selections for fixed $M$ and $n$, analyze $S$ as $\eta \downarrow 0$:
\begin{itemize}[leftmargin=1.8em,itemsep=2.5pt,topsep=3pt]
\item If $|I(S)| \ge d$ (Cases (a) and (b)), any $d$ of $\{x_t : t \in \mathcal{I}\}$ span $\mathbb{R}^d$, so the unperturbed empirical Gram matrix $G_S(0) = \sum_{(x, y) \in S(0)} x x^\top$ is strictly positive definite ($\lambda_{\min}(G_S(0)) > 0$). By continuity of $G_S(\eta)^{-1} X_S(\eta)^\top y_S$, $\hat{b}_\eta(S) \to \hat{b}_0(S)$ and $L_{D_M(\eta)}(\hat{b}_\eta(S)) / L_{D_M(\eta)}^\star \to L_{D_M}(\hat{b}_0(S)) / L_{D_M}^\star$.
\item If $|I(S)| \le d - 1$ and $S$ uses at most one index from $+$ and at most one index from $-$, the $|I(S)|$ distinct vectors in $S(0)$ are linearly independent, so $\mathrm{rank}(X_S(\eta)) = |I(S)| = \mathrm{rank}(X_S(0))$ stays constant for small $\eta > 0$. The Moore--Penrose pseudoinverse $X_S(\eta)^+$ is therefore continuous as $\eta \downarrow 0$, giving $\hat{b}_\eta(S) \to \hat{b}_0(S)$ and ratio $> d + 1$ by Case (c).
\item If $|I(S)| \le d - 1$ and $S$ uses at least two distinct indices from $+$ or from $-$, note first that for $d \ge 3$ with $e_1, e_2 \in S$, $q \in \mathrm{span}\{e_1, e_2\} \subseteq \mathrm{span}(S(0))$ implies $\mathrm{span}(S(\eta)) = \mathrm{span}(S(0))$, so $\hat{b}_\eta(S) \in \mathrm{span}(S(0))$ and Case (c) holds verbatim for all $\eta > 0$. Otherwise, $q_\pm \notin \mathrm{span}(S(0))$ (for $d = 2$, $S$ uses only $+$ or only $-$ since $n \ge 2$ and $e_1$ has multiplicity $1$; for $d \ge 3$, $|I(S)| \le d - 1$ and $\{e_1, e_2\} \not\subseteq I(S)$ imply $q \notin \mathrm{span}(S(0))$ because no $\le d - 1$ elements of $\mathcal{I} \setminus \{e_i\}$ span $e_i$). Let $b_0^\star \in \mathrm{span}(S(0))$ interpolate $y_t$ on $I(S)$ (for $d = 2$, $b_0^\star = y_\pm x_\pm$). Taking $b = b_0^\star$ (adjusted along the component of $q_\pm$ orthogonal to $\mathrm{span}(S(0))$ so that $q_\pm^\top b = 0$) achieves empirical loss $O(\eta^4)$ on $S(\eta)$. Since $\sin((j_2 - j_1)\eta) \asymp \eta$ on any two distinct copies $j_1 \ne j_2$ of $+$ (or $-$), any ERM $\hat{b}_\eta(S)$ with loss $O(\eta^4)$ must satisfy $q_\pm^\top \hat{b}_\eta(S) = O(\eta) \to 0$ and $x_t^\top \hat{b}_\eta(S) \to y_t$ for all $t \in I(S)$. For $d = 2$, $|q_\pm^\top \theta| > c$ forces $\|\theta - \hat{b}_\eta(S)\|_2^2$ to exceed $c^2$ in the limit; for $d \ge 3$ with $e_1, e_2 \notin I(S)$, $q \perp \mathrm{span}(S(0))$ gives $\hat{b}_\eta(S) \to b_0^\star \in \mathrm{span}(S(0))$; and for $d \ge 3$ with $e_1 \in I(S), e_2 \notin I(S)$ (or vice versa), $\hat{b}_{\eta, 2}(S) \to \hat{b}_{\eta, 1}(S) \to \theta_1 + 1 = c + 1$ gives $|\theta_2 - \hat{b}_{\eta, 2}(S)| \to c - 1 = 2d + 1$ (or $|\theta_1 - \hat{b}_{\eta, 1}(S)| \to c + 1 = 2d + 3$). In every case, $L_{D_M(\eta)}(\hat{b}_\eta(S)) / L_{D_M(\eta)}^\star$ remains strictly above $d + 1$ for small $\eta > 0$.
\end{itemize}
Taking $\eta \downarrow 0$ for each $M$ and then $M \to \infty$ establishes the lower plateau $(d + 1)/2$ on strictly distinct unit-sphere datasets.
\end{proof}

Two central directions remain open from the COLT 2025 note: Question 1 (unweighted mean estimation in $\mathbb{R}^d$ for $d \ge 2$) and the remaining intermediate weighted budgets $d < n < (m + 1)d$ of Questions 2 and 4. Determining the exact unit-sphere constant between $(d + 1)/2$ and $d + 1$ for unweighted linear regression in $d \ge 2$ is a further natural open question raised by Proposition 1.

\section*{References}
\begin{small}
\setlength{\parskip}{3.5pt}
\setlength{\parindent}{0pt}
\hangindent=1.6em\hangafter=1 Michal Derezi\'{n}ski and Manfred K. Warmuth (2017). Unbiased estimates for linear regression via volume sampling. In \textit{Advances in Neural Information Processing Systems (NeurIPS)}, vol. 30, pp. 3084--3093.

\hangindent=1.6em\hangafter=1 Dan Feldman (2020). Core-sets: An updated survey. \textit{WIREs Data Mining and Knowledge Discovery}, 10(1):e1335 (\href{https://arxiv.org/abs/2011.09384}{\nolinkurl{arXiv:2011.09384}}).

\hangindent=1.6em\hangafter=1 Steve Hanneke, Shay Moran, Alexander Shlimovich, and Amir Yehudayoff (2025a). Open Problem: Data Selection for Regression Tasks. In \textit{Proceedings of the Thirty-Eighth Annual Conference on Learning Theory (COLT)}, PMLR 291:6225--6229.

\hangindent=1.6em\hangafter=1 Steve Hanneke, Shay Moran, Alexander Shlimovich, and Amir Yehudayoff (2025b). Data Selection for ERMs. In \textit{Proceedings of the Thirty-Eighth Annual Conference on Learning Theory (COLT)}, PMLR 291:2634--2665 (\href{https://arxiv.org/abs/2504.14572}{\nolinkurl{arXiv:2504.14572}}).

\hangindent=1.6em\hangafter=1 Nick Littlestone and Manfred K. Warmuth (1986). Relating data compression and learnability. Unpublished manuscript.

\hangindent=1.6em\hangafter=1 Binghui Peng, Hantao Yu, Runzhou Tao, Steven Wang, Diyi Liu, and Tam\'{a}s Darvas (2026). Unweighted data selection for linear regression. GitHub repository \texttt{Pengbinghui/pipeline-math}, June 2026 (\href{https://github.com/Pengbinghui/pipeline-math/blob/main/papers/data-selection.pdf}{\nolinkurl{papers/data-selection.pdf}}).

\hangindent=1.6em\hangafter=1 Ernst Steinitz (1916). Bedingt konvergente Reihen und konvexe Systeme (Schlu{\ss}). \textit{Journal f\"{u}r die reine und angewandte Mathematik}, 146:1--52.

\hangindent=1.6em\hangafter=1 Guangjian Zhang (2026). Exact Recovery Thresholds for Weighted Data Selection in Vector-Valued Linear Regression. Preprint, \href{https://arxiv.org/abs/2608.30254}{\nolinkurl{arXiv:2608.30254}}.

\end{small}

\end{document}